\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.85in,centering,headsep=16pt]{geometry}
\usepackage{iftex}
\ifPDFTeX\usepackage[T1]{fontenc}\usepackage{lmodern}\fi
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}

\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\R}{\mathrm R}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\tr}{^{\top}}

\newcommand{\rtil}{\widetilde{\R}}
\author{Kevin Cui}
\date{January 3, 2027}
\thanks{AI-assisted research manuscript. No external peer review or formal certification is claimed.}

\title[Maximal border subrank]{Maximal border subrank:\\ normal forms, orbit closures and factorization}
\hypersetup{pdftitle={Maximal border subrank: normal forms, orbit closures and factorization}}
\newcommand{\bQ}{\underline{\mathrm Q}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Supp}{\operatorname{supp}}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\ta}{\mathcal T}
\newcommand{\bX}{\mathcal X}

\newcommand{\limitsto}{\rightsquigarrow}
\newcommand{\obl}{\boxtimes}

\newcommand{\diag}{\operatorname{diag}}

\begin{document}
\begin{abstract}
We describe the tensors degenerating to a diagonal
of full side length. In suitable bases such a tensor
is the diagonal plus entries of strictly positive
weight, with all entries one step away from the
diagonal zero. These bases of lines are unique up to
simultaneous permutation. Orbit closures inside this
class are given by faces of torus configurations.
We compute the dimension for every order and side
length, and give a finite rule for all components.
In order three the projective dimension is exactly
$(2n^3+3n^2-2n-3)/3$, giving all lower-order terms alongside
the leading coefficient $2/3$ (announced in talks by Draisma for
Chang--Draisma--Schnieper--Zuiddam and also obtained recently by Ganz)
and confirming that Chang's lower bound is sharp. Every full border
degeneration is realized by a single one-parameter degeneration.
The class is closed under taking direct summands and
Kronecker factors. Its isomorphism semiring is a free
commutative polynomial semiring. Its restriction spectrum
identifies exactly the spectral points bounded everywhere
by the largest singleton flattening. The proofs work in
arbitrary characteristic over algebraically closed fields.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{Maximal border subrank}

\section{The classification}
Let $F$ be algebraically closed and $k\ge3$. By equal
sides we mean $V_i=F^n$ for $1\le i\le k$, with
$n\ge1$, without imposing symmetry. Put
\[
 V=\bigotimes_i V_i,\qquad D=D_n=\sum_{j=1}^n e_j^{\otimes k},
 \qquad G=\prod_i\GL(V_i).
\]
Use $\cong$ for equivalence under invertible local linear
maps and $T\limitsto S$ for $S\in\overline{G T}$ in the
Zariski topology. The geometric border subrank $\bQ(T)$
is the largest $r$ such that $D_r$ is in the closure of
the set of images of $T$ by local maps to $F^r$.
In particular
\[
 \M_{k,n}=\{T:\bQ(T)=n\}=\{T:T\limitsto D_n\}.
\]
Every such tensor is concise, by the flattening ranks.
In equal sizes a restriction between concise tensors is
an isomorphism. This makes the distinction between
isomorphism and degeneration essential.

Write $\D$ for the diagonal cells of $[n]^k$. A
\emph{root cell} is obtained from a diagonal cell by
changing exactly one index. Its starting cell and
direction are unique because $k\ge3$. All other
off-diagonal cells will be called ordinary cells.
For an array of integers $w=(w_{ij})$ let
\[
 w(a)=\sum_i w_{i,a_i},\qquad
       \sum_i w_{ij}=0\quad(1\le j\le n).
\]
We only impose the second condition when we say the
weights are \emph{matched}. Matched weights are
\emph{regular} if only the diagonal cells have weight
zero. They are then distinct within each axis. Any
finite list of strict sign conditions feasible with
matched real weights is feasible with regular integer
ones. Indeed each off-diagonal linear form is nonzero
on the matched space, as is seen by varying two
axis weights on one label with opposite increments.
Perturb rationally and clear denominators.

\begin{definition}
A tensor is in normal form if it is $D+C$ with $C$
supported on ordinary cells and some matched regular
weights strictly positive on $\Supp C$. Put
\[
 \ta=\{(\diag(z_{i1},\ldots,z_{in}))_i:
         z_{ij}\in F^\times,\ \prod_i z_{ij}=1\ \text{for all }j\}.
\]
Use $S_n$ acting by the same label permutation in every
axis. The subgroup $\ta\rtimes S_n$ fixes $D$.
\end{definition}

\begin{theorem}\label{thm:normal}
A tensor is in $\M_{k,n}$ if and only if it is
isomorphic to one in normal form. Every isomorphism
between normal forms belongs to $\ta\rtimes S_n$.
For normal forms $D+C$ and $D+C'$ we have
\[
 D+C\limitsto D+C'
 \quad\Longleftrightarrow\quad
 C'\in\bigcup_{\pi\in S_n}\overline{\ta\cdot(\pi C)} .
\]
Equivalently, after simultaneous permutation and a
diagonal rescaling fixing $D$, retain just the entries
of $C$ of weight zero for some matched weights
nonnegative on $\Supp C$.
\end{theorem}

This is an orbit statement including the maps that
implement isomorphisms. In particular every full border
degeneration can be replaced by a single one-parameter
degeneration after a constant change of bases. This gives the maximal case of the issue in \cite[Section 7(3)]{BCDR},
and Proposition~\ref{prop:one} answers the question in
\cite[Section 13]{GanzSep} by showing that the minimal one-parameter
subrank of a cube of maximal border subrank equals $n$. In
characteristic zero, polystability of the unit tensor $D_n$
\cite[Theorem 4.3, Corollary 4.9]{BI} together with Luna's slice
theorem (cf.\ \cite[Remark 4.1]{KS}) provides a conceptual route to
the normal-form description of Theorem~\ref{thm:normal}; our direct
proof is self-contained and applies uniformly in arbitrary
characteristic.
Here the target may first be identified with any
isomorphic copy of the diagonal. A one-parameter
subgroup in fixed coordinates need not have \emph{the
specified} $D$ as limit from every representative.
No claim about nonmaximal border subrank follows by
discarding coordinates.

\begin{theorem}\label{thm:dim}
The affine dimension of $\M_{k,n}$, or of its closure,
is
\begin{equation}\label{eq:dim}
        \boxed{\displaystyle n^k-\sum_{j=1}^n j^{k-1}
                       + n+k\binom n2 .}
\end{equation}
The components of the closure are indexed by the
inclusion-maximal sets of positive ordinary cells of
matched regular weights, up to simultaneous permutation.
For such a set $A$ the dimension is
$|A|+kn(n-1)+n$.
\end{theorem}

For $k=3$ this gives affine dimension
$(2n^3+3n^2-2n)/3$ and projective dimension one
less, matching Chang's lower bound \cite[Theorem 1.4]{Chang}.
The leading dimension asymptotics $(1-1/k)n^k$ (and $2/3$ for $k=3$,
as asked in \cite[Section 7(1)]{BCDR}) were previously announced in
talks by Draisma \cite{DraismaTalks} (attributed to
Chang--Draisma--Schnieper--Zuiddam) and also proved independently in
the concurrent preprint of Ganz \cite[Theorem 1.4, Example 6.6,
Proposition 6.7]{GanzGen}. Here Theorem~\ref{thm:dim} establishes the
exact dimension formula with all lower-order terms in every order
$k\ge3$ and every characteristic, together with the full component
classification. The case $n=3$ with its three
components over $\CC$ was described by Gesmundo and
Keneshlou \cite[Theorem 5.4]{GK}.

\begin{theorem}\label{thm:free}
Fix $k$. If a direct sum or grouped Kronecker product
of tensors of positive format has equal sides and
maximal border subrank, both inputs must themselves
have equal sides and maximal border subrank. The
converse holds as well. Include a zero of
side length zero for the semiring operations. Up to
isomorphism the resulting semiring is
\[
                         \NN[\cP_k],
\]
where $\NN$ includes zero and $\cP_k$ consists of
the direct-sum indecomposable classes of side length
greater than one which have no Kronecker factorization
into smaller equal-sided tensors. In particular both
additive cancellation and cancellation of a nonzero
multiplicative factor hold, and a positive Kronecker
power determines the original class. Common direct
summands also cancel for degenerations within this
class.
\end{theorem}

Under an exact full restriction (which is an isomorphism between
concise tensors of equal sides), the multiplicative cancellation
statement can also be read as a cancellation result for exact
restriction. Recent work of Ganz establishes general direct-sum
cancellation for exact restrictions over infinite fields
\cite{GanzDirect} and analyzes catalytic and local-unitary
cancellation phenomena \cite{GanzLU,GanzCat,GanzGHZ}, showing that
cancellation for border degenerations can fail for general tensors
outside $\M_{k,n}$. Theorem~\ref{thm:free} shows that additive
degeneration cancellation holds throughout $\M_{k,n}$; we leave
multiplicative cancellation for general border conversion open.

\section{Flags and a determinant calculation}
We use two elementary features of the diagonal tensor.
They also separate the maximal case from a degeneration
to a smaller diagonal.

For integer weights $w$ on arbitrary fixed bases, denote by
$V_{\ge0}(w)$ the subspace supported on cells of
nonnegative weight. Use similar notation for the other
relations to zero. The weight filtration in each factor
has steps spanned by the vectors of weight at least a
specified cutoff. The product $P_w$ of the groups
preserving these filtrations preserves $V_{\ge0}(w)$.
Indeed a change of basis in $P_w$ only adds components of
equal or higher weight. For matched regular weights the
filtrations are complete flags, with the order possibly
different on every factor. The incidence of a tensor and
a tuple of flags on which it has nonnegative weights is
closed. On each usual echelon chart choose regular
adapted bases and impose vanishing on the negative
cells. Projectivity of the flags shows that the union
$G V_{\ge0}(w)$ is closed in $V$. For the opposite sign
use the opposite filtrations. These facts hold also for a
downset in any prescribed product of total orders.

\begin{lemma}[Matching in a downset]\label{lem:match}
If some translate of $D$ is supported in a downset of
the product of $k$ ordered bases, the downset contains
all cells of a perfect matching, one permutation of
$[n]$ in each axis. In particular if $S\cong D$ is
supported in $V_{\le0}(w)$ then
$W=\sum_{i,j} w_{ij}\le0$.
\end{lemma}
\begin{proof}
The flags whose adapted bases put $D$ in the downset
form a nonempty closed subset of a product of complete
flag varieties. Consider a one-parameter subgroup fixing
$D$ whose weights are distinct in each axis, for instance
$j$ on the first $k-1$ axes and $-(k-1)j$ on the last.
The limit of any point of the subset along this subgroup
exists by projectivity, remains in the subset and is
fixed. Its flags are coordinate flags, since an invariant
subspace for a diagonal torus with distinct characters
is a sum of its weight lines. Thus the entries of $D$ in
adapted coordinate bases supply the matching. Summing
the weights on it gives $W$. Ties can be broken arbitrarily
in the downset order.
\end{proof}

We use Laurent series to detect orbit closures. For
clarity, if a point lies in the closure of the image of
a morphism from an irreducible variety, one may choose
a formal arc to it, lifting the generic point to the
source after a finite extension. To see this, take the
closure of the graph in a projective compactification of
the source times the target. Projection to the target is
proper. Through a point in the fiber take an irreducible
curve with generic point in the graph, by the usual
curve-selection lemma (or by slicing an affine
neighborhood). Normalize at a point over the chosen one
and complete. Over $F$ the resulting complete discrete
valuation ring is $F[[t]]$. A constant image causes no
difficulty. This is the curve argument behind the
weight decompositions of \cite[Section 3]{BCDR}.

\begin{lemma}[The zero face]\label{lem:zero}
Suppose $S=(\bigotimes_i A_i)D$ with all $A_i$ invertible,
$S\in V_{\le0}(w)$ and $W=0$. With
\[
        m_{ij}=\max\{w_{ia}:(A_i)_{aj}\ne0\},
\]
the multiset of $m_{ij}$ in each factor is that of
the $w_{ia}$, and $\sum_i m_{ij}=0$ for every $j$.
In each $A_i$ replace every column by its highest
weight part. The resulting matrices $L_i$ are
invertible, and the weight-zero part of $S$ equals
$(\bigotimes_i L_i)D$.
\end{lemma}
\begin{proof}
A nonvanishing determinant term gives
$\sum_j m_{ij}\ge\sum_a w_{ia}$ for each $i$. Fix two
distinct axes $b,c$, contract every other axis against
an independent vector $x_i$ of indeterminates and
take the determinant of the resulting matrix. Up to a
nonzero scalar the polynomial is
\[
                         \prod_{i\ne b,c}\prod_j (x_i\tr A_i)_j .
\]
Its highest weighted degree, with the original weights
on the variables, is $\sum_{i\ne b,c}\sum_j m_{ij}$
because the top parts multiply in a polynomial domain.
Expanding the determinant in the tensor entries bounds
that degree above by $-\sum_a(w_{ba}+w_{ca})$. The
assumption $W=0$ identifies this upper bound with the
sum of the previous lower bounds. Since $k\ge3$, each
factor can occur as a contracted factor. Equality holds
on every axis.

Every nonvanishing determinant term of $A_i$ must
therefore use only highest column entries. This proves
the multiset assertion and $\det L_i=\det A_i$.
Write $\sigma_j=\sum_i m_{ij}$. At weight
$\max_j\sigma_j$ the top products of the corresponding
columns cannot cancel, since they are distinct members
of a tensor product basis. Thus $\max_j\sigma_j\le0$.
Their sum is zero, so every $\sigma_j=0$, and the stated
formula follows.
\end{proof}

\begin{proposition}\label{prop:one}
Every $T\limitsto D$ has, in suitable bases, the form
$D+E$ with all entries of $E$ of strictly positive
matched regular weight.
\end{proposition}
\begin{proof}
Take a Laurent series degeneration. Smith decomposition
on each axis writes its matrices as
\[
        G_i(t)\diag(t^{w_{ia}})_a B_i(t),
        \qquad G_i(t), B_i(t)\in\GL_n(F[[t]]) .
\]
Put $U=(\bigotimes_i B_i(0))T$ and
$S=(\bigotimes_i G_i(0)^{-1})D$. Entrywise comparison
gives
\[
          U\in V_{\ge0}(w),\qquad S\in V_{\le0}(w),
          \qquad U_0=S_0 ,
\]
where the subscript denotes the zero face. Indeed a
negative weight forces the corresponding series before
scaling to have vanishing constant term. A positive
weight forces a zero in the limit. No identification
of the other coefficients is used.

Lemma~\ref{lem:match} gives $W\le0$. On the other
hand $G V_{\ge0}(w)$ is closed and contains $T$, hence
also $D$. The same lemma with opposite signs gives
$W\ge0$. This is where the full side length is essential:
each $B_i(0)$ is invertible. Apply Lemma~\ref{lem:zero}
to $S$, then use the bases of highest columns $L_i$.
These are homogeneous for the old weights, so that
$U_0$ becomes $D$ and all remaining entries have strictly
positive weight. The new weights $m_{ij}$ are matched.
A small perturbation followed by clearing denominators
makes them regular without losing any strict inequality.
\end{proof}

There is also a short check on the necessity of $W=0$.
A translate of a tensor with negative total weights
and nonnegative support lies in a closed flag incidence
excluding the diagonal. In invariant-theoretic language
it is unstable. The proof above uses neither a
characteristic-zero compact group nor an identification
of the invariants of tensors.

\section{Eliminating roots and controlling changes of basis}
For regular matched $w$, write $U_w$ for the product
of unipotent groups adding strictly higher weights and
$U_w^-$ for its opposite. The flag fixed by $P_w$ will
be denoted $f_w$. The open chart through $f_w$ is
$U_w^- f_w$.

\begin{lemma}\label{lem:elim}
For $D+E$ of Proposition~\ref{prop:one} there is a
unique element of $U_w$ taking it to a tensor with all
root entries zero. It depends polynomially on the
entries of $E$. The same holds for nonzero diagonal
entries instead of ones, with inverses of the diagonal
entries allowed.
\end{lemma}
\begin{proof}
Each strictly raising variable $(i,a,j)$ adds a multiple
of $e_a$ to $e_j$ on axis $i$, with positive increase
$d=w_{ia}-w_{ij}$. It indexes exactly one positive root
cell. In the equation for that cell of weight $d$,
the variable appears with the nonzero diagonal coefficient
at $j$. All other terms, apart from the initial value,
use variables of strictly smaller increase. Indeed an
input of weight at least zero can lose no weight, and a
single move from the diagonal into the cell has unique
source and direction. Solve in order of increasing $d$.
\end{proof}

\begin{lemma}[Rigid flags]\label{lem:rigid}
Let $X=D+C$ be in normal form, and let $v$ be any
matched regular weights. Every flag tuple putting $X$
in $V_{\ge0}(v)$ is a simultaneous coordinate permutation
of $f_v$.
\end{lemma}
\begin{proof}
Choose $w$ strictly positive on $\Supp C$. Act on $X$
and the given flags by the weight subgroup of $w$. The
tensor $X(t)$ tends to $D$ and still has no root
entries. By closed incidence the limiting flags put $D$
in $V_{\ge0}(v)$. First we show that such flags are
simultaneous coordinate permutations even if the
limiting flags were obtained in some other way.

Write the diagonal in the adapted bases as
$(\bigotimes_i A_i)D$. Apply Lemma~\ref{lem:zero} with
$-v$. Thus each column has a lowest $v$-weight
component, assigning the columns bijectively to basis
lines in each axis. The weight sums for these assignments
are zero. As $v$ is regular, the assignments agree on
all axes. The matrices therefore belong to $P_v$ times
a common permutation, which gives the assertion about
the limiting flags.

Undo that common permutation, relabeling $X(t)$ along
with the flags. In the chart near $f_v$ the flags are
$u(t) f_v$ for $u(t)\in U_v^-(F[[t]])$ with $u(0)=1$.
Suppose $u(t)^{-1}=1+t^d Z+\cdots$ in the product
of groups, with $Z\ne0$ and $d>0$ minimal. Acting on
$X(t)$, the coefficient in degree $d$ at the negative
root cells is that of $Z\cdot D$, since $X(t)$ is
root-free, has constant term $D$ and the group is the
identity to lower orders. These root entries are exactly
the distinct strictly lowering variables of $Z$. They
cannot all vanish. This contradicts the adapted flag
equations. The flags are constant in the chart and hence
agree with their coordinate limits. Since the original
weight subgroup fixes every coordinate flag, the
original flags were those same flags.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:normal}]
Existence follows from Proposition~\ref{prop:one} and
Lemma~\ref{lem:elim}. Conversely the positive entries
vanish under the one-parameter subgroup of their
weights. If $gX=Y$ for normal forms, choose weights $v$
for $Y$. By Lemma~\ref{lem:rigid}, $g^{-1} f_v$ is
a simultaneous permutation of $f_v$. After permuting
$X$, we thus have $g\in P_v$. Its diagonal part must
fix $D$, since a raising transformation of a tensor in
$V_{\ge0}(v)$ does not change the diagonal. Its
unipotent part is trivial by Lemma~\ref{lem:elim},
since all root entries were zero at both ends.

For $g(t)X\to Y$ with $g(t)$ Laurent invertible, take
weights $w$ for $X$ and transport $f_w$ by $g(t)$.
The limit puts $Y$ in $V_{\ge0}(w)$ and by
Lemma~\ref{lem:rigid} is a simultaneous permutation of
$f_w$. Undo the permutation on the target side. In the
chart about $f_w$ multiply $g(t)$ on the left by a
regular matrix tuple tending to the identity to make it
lie in $P_w(F((t)))$. The limit remains the relabeled
$Y$. Factor the resulting element as $u(t)d(t)$, with
$u(t)$ raising unipotent and $d(t)$ diagonal.

The diagonal entries of $u(t)d(t)X$ are units with
constant term one. Apply the root elimination of
Lemma~\ref{lem:elim} to this entire series. It is regular
and specializes to the identity at the root-free limit.
By uniqueness over the Laurent field it is exactly the
operation $u(t)^{-1}$. Consequently $d(t)X$ has the same
limit. The valuations of $d(t)$ are matched, since the
diagonal entries tend to one. They are nonnegative in
total on each occupied cell and the leading units give
a constant element of $\ta$. This proves the required
necessity and the face description. The described
operations give actual degenerations. Conversely the
closure of each indicated torus orbit lies in the
full orbit closure, completing the proof.
\end{proof}

For a fixed support, the residual isomorphism test is
quite explicit. On each axis introduce one scalar per
label, eliminate the last axis by the diagonal equations,
and write the induced Laurent monomial map on the
occupied ordinary cells. For each simultaneous
permutation matching the supports, take the ratios of
the proposed new coefficients to the old ones. The
ratios come from a diagonal change exactly when the
Laurent monomials indexed by an integral basis of the
kernel of the exponent map all evaluate to one. This
follows by integer Smith normal form and existence of
roots in $F$, including in positive characteristic.
The same test after deleting a face complement, and
finite real linear feasibility, determine the border
order on these normal forms.

\section{Dimension and components}
For a set $A$ of ordinary cells simultaneously made
positive by matched regular weights let
\[
           \bX_A=G\bigl(D+F^A\bigr).
\]
Here $F^A$ is a coordinate subspace of tensors.
Its image family has irreducible closure.

\begin{lemma}\label{lem:component}
For two such sets $A,B$,
\[
 \dim\bX_A=kn(n-1)+n+|A|,\qquad
 \overline{\bX_A}\subseteq\overline{\bX_B}
 \ \Longleftrightarrow\ 
                \pi A\subseteq B\ \text{for some }\pi\in S_n.
\]
\end{lemma}
\begin{proof}
Consider the map from $G\times F^A$ onto $\bX_A$.
On a fiber, Theorem~\ref{thm:normal} implies that
the possible changes of the group element lie in
finitely many cosets of $\ta$. Once a group element
is fixed, the coefficient array is determined. The full
torus acts freely on the group coordinate and preserves
the fiber when acting inversely on the coefficients.
The fiber dimension is therefore $(k-1)n$ and the
dimension formula follows. Another check is to
differentiate at $(1,0)$. The orbit directions span
exactly the diagonal and root cells, and the additional
$|A|$ directions are independent.

The reverse implication for inclusion is immediate.
For the forward implication choose $D+C$ with every
entry on $A$ nonzero. If it lies in $\overline{\bX_B}$,
take a curve $g(t)(D+C_B(t))$ to it with
$C_B(t)\in F((t))^B$. The transported flags for weights
positive on $B$ limit to coordinate flags as in
Theorem~\ref{thm:normal}. The same chart and root
elimination work with these varying coefficients,
since all Laurent inputs have zero root entries.
After a fixed permutation the resulting diagonal
changes preserve support in $\D\cup B$, including
at the limit. This proves the assertion.
\end{proof}

Here is the extremal count for the dimension. For
matched regular $w$ put $P(w)=\{a:w(a)\le0\}$.

\begin{lemma}[Counting by distinct labels]\label{lem:count}
For any matched weights,
\[
                        |P(w)|\ \ge\ \sum_{j=1}^n j^{k-1}.
\]
Equality is possible with regular weights.
\end{lemma}
\begin{proof}
Partition all words $a\in[n]^k$ by their exact set of
labels $L$. For each nonempty $L$ choose a cycle on its
$m=|L|$ labels and rotate the labels simultaneously in
a word. Each orbit has $m$ members and the total weight
over it is $\sum_{j\in L}\sum_i w_{ij}=0$. Thus at
least $1/m$ of this part has nonpositive weight.
The number corresponding to $1/m$ is exactly the
number of those words whose first letter is the largest
label of $L$, by symmetry. Summing over the first
letter gives the stated sum.

For equality take an integer $R>k$ and use
\[
             w_{1j}=-(k-1)R^j,\qquad w_{ij}=R^j\quad(i>1).
\]
An off-diagonal word has negative weight precisely
when its first letter is a maximum. On the diagonal
the weight is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dim}]
The union of the finitely many $\bX_A$ is exactly
$\M_{k,n}$ by Theorem~\ref{thm:normal}. The inclusion
test gives the component statement. For regular matched
weights exactly $k\binom n2$ root cells have positive
weight, one per direction and unordered pair of
labels. Thus the largest size of $A$ is
$n^k-\sum_{j=1}^n j^{k-1}-k\binom n2$ by
Lemma~\ref{lem:count}. Substitute into
Lemma~\ref{lem:component}.
\end{proof}

For example at $k=n=3$, the six ordinary cells are
the permutations of three letters. Their weights
range over the subspace in which the even sum and
the odd sum are both zero. Indeed the unrestricted
linear map on the nine weights can be viewed as the
unoriented incidence map of $K_{3,3}$, joining an
even to an odd permutation sharing a prescribed
letter in a prescribed place. Imposing the three
matching equations restricts the image to dimension
four: the kernel on the matched space consists of
the constant weights on each axis with sum zero.
To see this, exchanging two assigned labels in a
permutation shows that the difference of their
axis weights is independent of the axis. The matching
equations then force that difference to vanish.
A maximal positive set misses one permutation of
each parity. There are nine choices, in three
orbits under simultaneous label permutation,
distinguished by the position where the two missing
permutations agree. We recover three components of
affine dimension $25$ in every characteristic.
The weight computations here are over the reals,
regardless of the tensor field.

\section{Passing to factors}
For a normal form $X$ consider the finite relation
$R_X=\Supp X$ on the labels, including every loop
$(a,\ldots,a)$. Its connected components are those
of the undirected graph joining any two distinct
labels that occur together in some tuple. Theorem
\ref{thm:normal} makes these components intrinsic.
A restriction to a subset of labels means the
principal subarray on that subset in all axes. It
is again a normal form.

\begin{proposition}\label{prop:reflect}
For equal-sided tensors $T,S$ of positive sizes
$n,m$, respectively, we have
\[
 \begin{split}
 \bQ(T\oplus S)=n+m&\ \Longleftrightarrow\
                        \bQ(T)=n,\quad\bQ(S)=m,\\
 \bQ(T\obl S)=nm&\ \Longleftrightarrow\
                        \bQ(T)=n,\quad\bQ(S)=m.
 \end{split}
\]
Moreover, rectangular inputs of positive dimensions whose
sum or product has equal sides and maximal border subrank
necessarily have equal sides themselves.
\end{proposition}
\begin{proof}
For the backward implications use normal forms.
Disjoint union and componentwise product preserve
the diagonal and introduce no root cells. Use the
original weights on disjoint blocks, and sums of
the two weights on pairs of labels for a product.
Perturb to regular weights. More explicitly, a
nondiagonal product tuple projects to a nondiagonal
tuple of at least one input, and if it is occupied
that projection differs in at least two positions
from every constant tuple.

Suppose $T\oplus S$ has full border subrank and put
it into normal form $X$. A one-dimensional torus
acts by $z$ on the $T$ block of one axis and $z^{-1}$
on another, and trivially elsewhere. It fixes $X$
in the new coordinates. Its image is diagonal by
Theorem~\ref{thm:normal} and connectedness of the
torus. The $T,S$ blocks on each of the two axes
are therefore coordinate subspaces, regardless of
their dimensions. Pair the first
axis with every other axis to obtain this conclusion
on all axes. The diagonal coefficients of $X$ are
nonzero, forcing the partitions of the labels into
blocks to agree. This also forces equal sides
on each input. Each input is isomorphic to a
principal subarray.

Now let $X\cong T\obl S$ be a normal form, and on
axis $a$ write $b_{a,j}$ for the corresponding basis
of $V_a\otimes W_a$ on the original product space.
The square $X\obl X$ is already in normal form. It
has an automorphism interchanging the two copies of
$T$ while leaving the two copies of $S$ alone. On
each factor the operation is the partial swap
\[
 (v\otimes w)\otimes(v'\otimes w')
        \ \longmapsto\ (v'\otimes w)\otimes(v\otimes w').
\]
By Theorem~\ref{thm:normal} it sends the lines of
$b_{a,i}\otimes b_{a,j}$ to such lines by the same
permutation of label pairs on every axis.

First take $i=j$. If $b_{a,i}$ has matrix rank $d$
across $V_a,W_a$, the partially swapped square has
matrix rank $d^2$ across the two grouped copies.
This follows at once on writing it in rank bases as
$\sum_{u,v=1}^d(e_v\otimes f_u)\otimes(e_u\otimes f_v)$.
The image must be simple across copies, hence $d=1$.
Write the basis lines as pairs $(L_{a,i},M_{a,i})$
of lines on the original factors. Taking all $i,j$
shows closure of this set under forming the crossed
pairs. Thus the set is a complete rectangle.
The lines in each projection span its factor, and
their numbers multiply to the side length of $X$,
so they form bases
of lines on the two factors. Moreover the two
partitions by first and by second coordinate are
independent of $a$: equality of the first lines for
$i,j$ is detected by the partial swap fixing the
ordered pair $(i,j)$, and equality of the second
lines by its sending $(i,j)$ to $(j,i)$.

The block counts on each axis thus coincide even if
we initially allowed rectangular inputs. Write the
common counts as $n,m$. We can choose product bases with
one common labeling by $[n]\times[m]$ on all axes.
This only rescales the coordinates of $X$. In these
bases the coefficients are products of entries of
the two input arrays. All their diagonal entries
are nonzero. Fix one second label on every axis
to obtain a nonzero multiple of the first array
and similarly for the second. Each is a rescaling
of a principal subarray of $X$. This proves both
claims without a product theorem for polystability.
\end{proof}

\begin{corollary}\label{cor:connected}
Decomposition into direct-sum indecomposables of
equal-sided format is unique up to isomorphism and
order. An array in normal form is indecomposable
exactly when $R_X$ is connected. Products of
connected arrays are connected.
\end{corollary}
\begin{proof}
Every splitting is a coordinate splitting by the
torus argument, and every component splitting works.
For the product one can move in either factor along
tuples while holding the other at a loop.
\end{proof}

\begin{proposition}[Direct-sum cancellation for border conversion]
Let $X,Y$ be of the same side length, and $Z$ of
any side length, all of maximal border subrank.
Then
\[
       X\oplus Z\limitsto Y\oplus Z
                \quad\Longleftrightarrow\quad X\limitsto Y .
\]
\end{proposition}
\begin{proof}
It suffices to cancel one connected $Z$. Use normal
forms. By Theorem~\ref{thm:normal}, each target
component lies wholly on labels from one source
component. Each source component degenerates to
the sum of all target components assigned to it.
Indeed one restricts the matching, the scaling and
the weights to its labels. The target $Z$ comes
from a source component $A$. If this is the
displayed source $Z$, the entire source $Z$ was
used, by cardinality. Otherwise write the two local
conversions as $A\limitsto Z\oplus B$ and
$Z\limitsto C$, allowing $B=0$. They give
$A\limitsto B\oplus C$ by transitivity. All other
components are unchanged in the assignment. This
gives the desired conversion with $Z$ removed.
The converse follows by direct sum.
\end{proof}

\section{A metric and unique factorization}
We construct an intrinsic finite metric on each
connected component. A small detail matters: it must
be possible to realize the metrics for multiple
factorizations of one array using the \emph{same}
metric on the array. Choosing separating weights
independently does not ensure this.

\begin{lemma}[Compatible lengths]\label{lem:length}
For every normal form $X$ there are nonnegative
lengths $\ell_N^X(e)$ on its occupied tuples $e$,
defined for all sufficiently large integers $N$,
such that
\begin{enumerate}
\item they are zero exactly on the loops,
\item they depend only on the relation up to relabeling,
\item for every factorization in normal forms and every
common sufficiently large $N$,
\[
             \ell_N^{X\obl Y}(e,f)=\ell_N^X(e)+\ell_N^Y(f).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
This construction uses positive real numbers on a
finite set, even for tensors in positive characteristic.
Start with mass $1/|R_X|$ on each tuple. Repeatedly
cycle through the axes in order, scaling all masses
in each fiber of the current axis so that its marginal
is uniform on the $n$ labels. The loops ensure positive
marginals. Call the mass vector after $N$ steps $p_N$.
For a product it is exactly the product of the two
mass vectors at every step, by induction on the updates.

These iterations converge to the uniform measure $d$
on the loops. Here is a direct proof. The nonnegative
quantity
\[
        \sum_{e\in\D} \frac1n\log\frac{1/n}{p_N(e)}
\]
decreases at every update by
$\sum_j (1/n)\log((1/n)/m_j)$, where $m$ is the
current marginal being corrected. Both inequalities
follow from the arithmetic-geometric mean inequality.
The decrements tend to zero, which forces these
marginals to converge to uniformity by compactness
and strict equality in that inequality. The change
in total variation at each update therefore tends
to zero. With a fixed cycle length $k$ every
accumulation point has all marginals uniform.
Its expectation of a matched weight function is
zero. Choosing one positive on all occupied
nonloops forces the point to be $d$.

Write $\delta(j)$ for the loop at $j$. Set
\[
           \ell_N^X(e)=\log\frac{p_N(\delta(e_k))}{p_N(e)} .
\]
For sufficiently large $N$ all nonloop lengths are
positive, since there are finitely many entries.
Multiplicativity of the masses proves additivity of
the lengths. In any finite comparison one may take
one $N$ large enough for all arrays at issue.
\end{proof}

On a connected array $X$ put the distance between two
labels equal to the infimum of the sums of lengths of
tuples along paths joining the labels. A step may use
any two labels of an occupied tuple, regardless of
position. All distances between distinct labels are
positive, with minima attained, and the symmetry and
triangle conditions hold. A product has the $\ell^1$
product metric. Indeed any path projects to paths
whose lengths sum to its length. Conversely paths
can be lifted one factor at a time with loops in the
other factors.

\begin{lemma}\label{lem:box}
In a finite product of metric spaces with sum metric,
a nonempty set containing the full metric interval
between any two of its points is the product of its
projections. A layer obtained by varying one coordinate
and fixing all others has this interval property.
\end{lemma}
\begin{proof}
Every coordinatewise mix of two points is on their
metric interval, the set of points giving equality
in the triangle inequality. Repeated mixing proves
the first assertion. In a layer, moving away from
a fixed coordinate would contribute strict excess
in the triangle inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:free}]
It remains to factor connected classes. Suppose a
connected array admits two product decompositions
into connected arrays $A_i$ and $B_j$. Use normal
forms throughout. By Theorem~\ref{thm:normal} the
label sets are identified by an isomorphism of
relations and the entries by a diagonal rescaling
preserving the loops. Choose common lengths as above.
Fix one base label $o$. Let $L_i$ be the layer of
$A_i$ through $o$ and $M_j$ that of $B_j$. Each
has the interval property in the common metric.
In the $B$ coordinates the layer $L_i$ is the
product of its projections, which can be identified
with the sets $L_i\cap M_j$ by fixing every other
coordinate at $o$.

The principal subarray on $L_i$ is $A_i$ in the
first product. In the second it is the product of
the principal subarrays of $B_j$ on these very
projections. Restricting a diagonal rescaling
preserving loops to the same labels is again such
a rescaling. Thus, writing $H_{ij}$ for the
principal subarray on $L_i\cap M_j$, we have
\[
          A_i\cong\mathop{\boxtimes}_j H_{ij},
          \qquad
          B_j\cong\mathop{\boxtimes}_i H_{ij}.
\]
The second formula follows by symmetry. These are
factorizations of the arrays with coefficients, not
only their supports. When both original decompositions
are into nontrivial indecomposables for multiplication,
exactly one $H_{ij}$ per row and column has more than
one label. This gives uniqueness. Existence follows
by decreasing the side length. Together with
Corollary~\ref{cor:connected} and distributivity
this proves the polynomial description.
The semiring embeds in the integral domain
$\ZZ[\cP_k]$. Cancellation follows, and
$A^m=B^m$ implies $A=B$ by factoring the difference,
since the other factor is nonzero for $A$ or $B$
nonzero. The preceding section proves the remaining
conversion statement.
\end{proof}

The variables in this polynomial description are
isomorphism classes. Their evaluation at arbitrary
positive real numbers gives many semiring characters
on this restricted class. Such evaluations need not
be monotone under general tensor restriction and
are not asserted to extend to Strassen's spectrum.

\section{The induced spectrum and what it forgets}
Give the semiring of Theorem~\ref{thm:free} the order
induced by \emph{all} tensor restrictions between its
elements, also across different sizes. Write $\Delta$
for Strassen's spectrum of all $k$-tensors over $F$,
and $\Delta_{\M}$ for this smaller semiring's spectrum.
In either case a point is a nonnegative additive,
multiplicative, restriction-monotone map taking value
one on $D_1$. Both spaces have the topology of pointwise
convergence. Put
\[
    d(T)=\max_i \rk_i(T),\qquad
    K=\{f\in\Delta:f(T)\le d(T)\ \text{for every }T\},
\]
where $\rk_i$ is the singleton flattening rank. The
set $K$ is nonempty, since it includes each singleton
flattening. On the full class $d$ is side length, a
spectral point denoted by $d_{\M}$.

For a nonzero tensor $T$ take concise sides $a_i$ and
$N=\sum_i a_i$. Assign each axis a separate block
of labels of size $a_i$ in $[N]$. Embed $T$ in the
product of its assigned blocks and set
\[
                         E(T)=D_N+\iota T .
\]
For each label assign weight $k-1$ on its assigned
axis and $-1$ on the others. The weights are matched
and strictly positive on the embedded entries, which
are ordinary cells. Hence $E(T)$ is a normal form
after perturbing the weights. The embedded part can
be recovered by projection. Since any ordinary
sum is a restriction of the corresponding direct
sum, every $f\in\Delta$ satisfies
\begin{equation}\label{eq:embed}
       \max\{N,f(T)\}\ \le\ f(E(T))\ \le\ N+f(T).
\end{equation}
Here we used the familiar monotonicity of spectral
points under degeneration. In this case it follows
directly: a matched weight degeneration gives a
polynomial in one variable with constant term the
diagonal. Interpolating its $m$th grouped power at
$O(m)$ nonzero parameters gives a restriction from
$O(m)$ direct copies of the original power. Apply $f$
and take $m$th roots. This proves $f(X)\ge n$ on every
$X\in\M_{k,n}$.

\begin{theorem}\label{thm:quot}
Restriction induces a homeomorphism
\[
                 \Delta/K\ \simeq\ \Delta_{\M},
\]
where the entire closed set $K$ is identified to
the single point $d_{\M}$ and no other points are
identified. Explicitly, given $\chi\in\Delta_{\M}$ and
$P\in\M_{k,b}$ with $\chi(P)>b$, its unique extension
is given on every nonzero $T$ by
\begin{equation}\label{eq:recover}
\begin{aligned}
 f(T)&=\lim_{m\to\infty}
     \frac{\chi(E(T\obl P^{\obl m}))}{\chi(P)^m},\\
 0&\le \frac{\chi(E(T\obl P^{\obl m}))}{\chi(P)^m}-f(T)
  \le \left(\sum_i\rk_i(T)\right)
                     \left(\frac b{\chi(P)}\right)^m .
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Strassen's extension theorem for subsemirings with
induced order \cite[Proposition 3.3]{Str}, also stated
in \cite[Proposition 2.15]{VZ}, gives surjectivity.
The subsemiring embeds because every positive-size
member is concise. The lower bound just proved shows
that $d_{\M}$ is least and that each point of $K$
restricts to it. If a point restricts to $d_{\M}$,
apply \eqref{eq:embed} to $T^{\obl m}$. Then
$f(T)^m\le\sum_i\rk_i(T)^m$. Taking roots gives
membership in $K$. For any other restriction choose
$P$ as in the theorem and apply \eqref{eq:embed}
to the indicated product. This proves
\eqref{eq:recover}, including uniqueness. A continuous
surjection from a compact space to a Hausdorff space
is a quotient map.
\end{proof}

The quotient is also relevant to asymptotic rank.
Write $\rtil(T)=\max_{f\in\Delta} f(T)$ by Strassen
duality. From \eqref{eq:embed},
\begin{equation}\label{eq:rank}
      \rtil(T)=\lim_{m\to\infty}
                         \rtil(E(T^{\obl m}))^{1/m}.
\end{equation}
Indeed $\rtil(T)\ge d(T)$, so the factor loss
before roots is at most $k+1$. For example, if $M_a$
is square matrix multiplication with $a\ge2$, the
single family $E(M_{a^m})$ consists of normal forms
of side $3a^{2m}$ and
\[
       a^{m\omega_F}\le \rtil(E(M_{a^m}))
                            \le a^{m\omega_F}+3a^{2m}.
\]
Here we use the usual characterization
$\rtil(M_b)=b^{\omega_F}$. The same limiting
exponent holds for ordinary tensor rank by applying
the elementary upper and lower comparisons with
ordinary rank before taking roots. In particular
the asymptotic rank conjecture on the full class
is equivalent to the unrestricted conjecture for
the same order. In contrast, every member of the
class has asymptotic subrank exactly its side length
by the interpolation argument and the flattenings.

\begin{proposition}\label{prop:compare}
For $f,g\in\Delta$ the following are equivalent.
\begin{enumerate}
\item $f|_{\M}\le g|_{\M}$.
\item For every $T$, $f(T)\le \max\{g(T),d(T)\}$.
\item There are nonnegative $t,\theta_1,\ldots,\theta_k$
summing to one such that for every nonzero $T$,
\[
        f(T)\ \le\ g(T)^t\prod_i\rk_i(T)^{\theta_i}.
\]
\end{enumerate}
In particular $K$ consists of the spectral points
dominated by a single weighted geometric mean of the
singleton flattenings.
\end{proposition}
\begin{proof}
Apply the first assertion to $E(T^{\obl m})$ and
use \eqref{eq:embed}. Taking roots gives the second
assertion. Conversely on the full class $g\ge d$.
The third implies the second directly. To prove
the third, consider any finite list of nonzero
tensors and their vectors of log ratios
\[
      \left(\log\frac{g(T)}{f(T)},
           \log\frac{\rk_1(T)}{f(T)},\ldots,
           \log\frac{\rk_k(T)}{f(T)}\right).
\]
The second assertion on products with repetitions
says that no rational convex combination of these
vectors is strictly negative in every coordinate.
The same holds for real combinations by density.
Separate their convex hull from the open negative
orthant. The separating normal can be chosen
nonnegative and normalized to sum one. Compactness
of that simplex gives a common choice for every
tensor. Taking $g$ to be a singleton flattening
gives the last assertion.
\end{proof}

The inverse in Theorem~\ref{thm:quot} need not
preserve the pointwise order even away from the
collapsed point. Over $\CC$ take four axes,
$g=\rk_{\{1,2\}\mid\{3,4\}}$ and interpolate $g$
with $\rk_1$ at any $0<t<1$ as in
\cite[Theorem 2.10 and Section 3]{VZ}. The resulting
spectral point $f$ satisfies $f\le g^t\rk_1^{1-t}$
with equality on tensors invariant under a finite
group acting irreducibly on the first axis.
Use $L_{ij}$ for a size-two identity between axes
$i$ and $j$ with singleton others. On $L_{12}$ the
two values are $f=2^{1-t}>1=g$, and on
$L_{13}\obl L_{24}$ they are $f=2^{1+t}$ and
$g=4$, both strictly greater than $d=2$. Signed
permutations on the first wire give the required
finite group. Proposition~\ref{prop:compare}
nevertheless gives $f|_{\M}\le g|_{\M}$.

For order three, writing $\omega_{\mathrm{c}}$ for the complex matrix multiplication exponent, the same phenomenon follows under
the hypothesis $\omega_{\mathrm{c}}>2$. Choose $g$ attaining
$\rtil(M_2)=2^{\omega_{\mathrm{c}}}>4$. The three wire
values multiply to $g(M_2)\le7$ by Strassen's
seven-product algorithm, so some $L_{ij}$ has
$g(L_{ij})<2$. Interpolate with $\rk_i$. Equality
in the geometric mean holds on this wire and on
$M_2$, using the two independent signed permutation
groups acting irreducibly on the two incident wire
factors at site $i$. Thus $f(L_{ij})>g(L_{ij})$
and $f(M_2)>4$. This argument separates the
conditional order-three conclusion from the
unconditional quotient theorem.

Over $\CC$, the interpolation contracting the
spectrum to a singleton flattening
\cite[Section 3.5]{VZ} preserves $K$ by the
geometric mean upper bound. Hence it descends to
a contraction of $\Delta_{\M}$ fixing its least
point. Joint continuity follows by taking the
product of the compact quotient map with the unit
interval.

We close with two limitations. The quotient identifies
all points in $K$, including all singleton flattenings,
even though they differ on rectangular tensors. Also
the polynomial generators encode multiplication and
addition. Testing membership in the spectrum still
requires every induced restriction inequality.
Treating these variables as freely assignable prices
would discard precisely these inequalities.

\subsection*{Use of AI tools}
OpenAI Codex was used extensively in developing the mathematical
arguments, checking finite examples, and drafting and revising the text.
No formal proof assistant was used, and no independent human peer review
is claimed.

\end{document}